\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts,tikz}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Universality of rank-two $q$-matroid realization spaces}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Universality and Singularities of Rank-Two q-Matroid Realization Spaces},
  pdfkeywords={q-matroids, realization schemes, universality, singularities, finite fields}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\rQ}{\mathcal R}
\newcommand{\LL}{\mathcal L}
\newcommand{\GG}{\mathcal G}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\im}{im}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Universality and Singularities of Rank-Two\\
$q$-Matroid Realization Spaces}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Over each finite field $F=\F_q$, we realize arbitrary singularities in rank two while prescribing the rank of every $F$-subspace. Given a nonempty affine $F$-scheme $X$ of finite type, we construct a loopless $q$-matroid whose normalized realization scheme is geometrically connected and contains an open isomorphic to an open of $X\times_F\A^s_F$ surjecting onto $X$. This preserves nonreduced structure up to smooth factors. Rank two is minimal. The proof encodes a framed rank-three matroid on $m$ labels in ground dimension at most $4m(m-1)$. We compute the full space of quadratic identities over $F$ in this encoding. For integral $X$, a different construction gives a dense principal open of $X$ as the entire realization scheme, without extra variables. An explicit example over $\F_2$ realizes the dual numbers over $\F_{2^{162}}$ in ground dimension $22$.
\end{abstract}


\section{How much geometry can rank two carry?}\label{sec:intro}
A rank-two ordinary matroid specifies zero columns and parallel classes. After fixing a basis, the other classes have distinct directions, with a free scale for each remaining nonzero column. These choices give a smooth realization space. What changes if one must also specify the rank of every subspace of a fixed $F$-vector space?

The determinant of the two columns $(a,c)^{\mathsf T}$ and $(d,b)^{\mathsf T}$ tests the equation $ab=cd$. In a $q$-matroid the entries can range over prescribed $F$-linear combinations of matrix entries. Such tests can encode arbitrary local equations. The difficulty is to enforce the desired equations while accounting for all the other pairs at the same time.

Write $\rQ(Q)$ for the scheme of matrices realizing $Q$ on its labelled ground space, with a chosen basis mapped to the identity. We keep the determinantal ideals, including their possible nilpotent structure. Section~\ref{sec:model} gives the precise convention.

\begin{theorem}[Universality over a fixed finite field]\label{thm:main}
Let $X$ be a nonempty affine scheme of finite type over $F=\F_q$. There exist a loopless rank-two $q$-matroid $Q$, an integer $s\geq 0$ and open subschemes
\[
 U\subseteq \rQ(Q),\qquad V\subseteq X\times_F\A^s_F
\]
with $U\simeq V$ over $F$ and $V\to X$ surjective. The whole scheme $\rQ(Q)$ is geometrically connected, and $Q$ is representable over a finite extension of $F$.
For every algebraically closed extension $K/F$ and $x\in X(K)$ there is a lift $y\in U(K)$. At each such lift,
\begin{equation}\label{eq:completion}
 \widehat{\mathcal O}_{\rQ(Q)_K,y}
 \ \simeq\ \widehat{\mathcal O}_{X_K,x}[[z_1,\ldots,z_s]].
\end{equation}
Among all ranks, two is the least for which all such local types occur up to formal power series variables.
\end{theorem}

The surjection comes from an open part of a single connected scheme. For disconnected $X$ it cannot extend to a surjection from that entire scheme. Even on $U$, a lift over a prescribed finite field need not exist.

\begin{theorem}[Integral targets]\label{thm:domain}
For a finitely generated $F$-algebra $A$ that is a domain, there are $0\ne g\in A$ and a loopless rank-two $q$-matroid $Q'$ with
\[
                  \rQ(Q')\simeq \Spec A[1/g].
\]
If a division-free computation of defining relations on algebra generators uses $L$ gates in total, counting all inputs even if unused, the ground dimension can be taken at most $2(L+1)$.
\end{theorem}

The two open subsets play different roles. Theorem~\ref{thm:main} retains every geometric point of the target and allows extra parameters. Theorem~\ref{thm:domain} retains the function field exactly and can discard a closed subset of the target. In Section~\ref{sec:double} we exhibit a nonreduced scheme that also occurs exactly.

\subsection*{Prior work and the main difficulty}
For ordinary rank-three configurations, Lafforgue~\cite[Proposition~I.13 and Theorem~I.14]{laff} gives both a nonempty open of a reduced target and a surjective open in a product with affine space. He credits the integral observation to Gabber. These are the ordinary analogues of the two conclusions above. We use the latter form of Mn\"ev universality as stated by Cartwright~\cite[Theorem~5.3]{cartwright17}. Lee and Vakil~\cite[Theorem~1.2]{leevakil20} treat incidence schemes with marked intersections. Roy~\cite[Section~8.3]{roy} transfers the ordinary input to sparse point-line systems.

For $q$-matroids we use the rank-function framework of Jurrius and Pellikaan~\cite{jp}. Degen and K\"uhne~\cite{degen} characterize representability by the zero patterns of determinant polynomials. Qiu, Smaldore, Wang, Zanella and Zullo~\cite{qiu} obtain nonrepresentable rank-two examples from partial spreads. Our problem is to control the scheme of \emph{all} realizations of a single representable rank function. Theorem~\ref{thm:reduce} makes this passage from ordinary rank three to subspace rank two over the specified field, including characteristic two.

An incidence can be encoded by making three vectors sum to zero. The same projective point may then have several representatives, so we impose proportionality between them. But a $q$-matroid automatically tests many further determinants. An unintended determinant could vanish at every field-valued configuration and still remove an infinitesimal deformation. We compute the entire space of quadratic identities over $F$ in Section~\ref{sec:kernel}. Its generators are precisely the minors expressing proportionality. This calculation makes it possible to reconstruct an open chart over arbitrary test rings in Section~\ref{sec:chart}. We prove geometric connectedness separately, by moving every realization into a common locus where all representatives lie in a plane.

\section{Normalized matrices and products of scalars}\label{sec:model}
\subsection{The scheme convention}
A $q$-matroid $Q$ on a finite-dimensional $F$-space $H$ has an integer rank function $r$ on the subspaces such that $0\le r(S)\le\dim_F S$, $r$ is monotone under inclusion, and
\[
 r(S+T)+r(S\cap T)\le r(S)+r(T).
\]
It is loopless if $r(S)>0$ for $S\ne0$. Put $r_0=r(H)$. A representation over an extension field $K$ is an $F$-linear map $f:H\to K^{r_0}$ with $\dim_K\langle f(S)\rangle_K=r(S)$. Conversely such image dimensions define a $q$-matroid, by the dimension formula and the inclusion of the span of $f(S\cap T)$ in the intersection of the two spans.

Choose an ordered basis of an $r_0$-space of rank $r_0$. Starting from zero, one can always adjoin a line raising the rank by one until it reaches $r_0$. Otherwise submodularity would leave the rank unchanged even on adjoining all lines.

For a commutative $F$-algebra $B$, a point of $\rQ(Q)(B)$ is an $F$-linear map $H\to B^{r_0}$ sending the chosen vectors to the standard basis. We require that the matrix of images of an $F$-basis of each $S$ have all minors of size $r(S)+1$ zero and that its minors of size $r(S)$ generate $B$. The empty minor is $1$. These conditions define a locally closed scheme of finite type, independently of the bases of the $S$. A change of normalizing basis gives an isomorphism by inverting the corresponding matrix of images. We quotient only by changes of basis in the target. In particular, independent column scalings can change the prescribed ranks of linear combinations.

For a representable rank function these conditions agree scheme-theoretically with testing maximal determinants on bases and nonbases. To see this, fix $S$ of rank $k$. In one field realization select $k$ vectors in $S$ spanning its image, and extend them to an ordered basis of a full-rank subspace using $r_0-k$ further ground vectors. Over a test algebra the resulting square matrix is invertible by the basis test. In these coordinates every vector of $S$ has its last $r_0-k$ entries zero, by replacing each of the last columns in turn and using the vanishing determinant tests. The first $k$ columns already give the required lower rank bound. The converse follows by testing the $r_0$-dimensional subspaces, with dependent tuples giving zero automatically.

\subsection{A scalar presentation}
Let $W$ be a finite-dimensional $F$-space, $e\ne 0$ in $W$, and $\iota:W\hookrightarrow L$ an $F$-linear injection into a field extension with $\iota(e)=1$. Define $Q(\iota)$ on $W\oplus W$ by the columns
\[
       (a,b)\longmapsto (\iota(a),\iota(b))^{\mathsf T}.
\]
It is loopless of rank two. Normalize at $(e,0),(0,e)$. Write $[u]$ for the linear element associated to $u$ in $S_W=\Sym_F(W)$. For $a,b,c,d\in W$ consider
\[
       \Delta(a,b,c,d)=[a][b]-[c][d].
\]
Let $J$ be generated by all $\Delta$ vanishing under $\iota$. Let $H_\iota$ be the product of all remaining $\Delta$ and all $[u]$ with $u\ne0$. These lists are finite. Each $\Delta$ is a determinant on a pair of ground vectors. Some quadratic identities on $W$ may require more than two products.

\begin{lemma}[Two copies]\label{lem:copies}
There is a natural isomorphism
\begin{equation}\label{eq:scalar}
 \rQ(Q(\iota))\simeq
 \Spec\big((S_W/(J,[e]-1))[1/H_\iota]\big).
\end{equation}
\end{lemma}
\begin{proof}
Over $B$ the two axes have rank one and contain the normalizing columns. Thus the image of $(a,b)$ is $(\psi_1(a),\psi_2(b))^{\mathsf T}$ for $F$-linear maps with $\psi_i(e)=1$. The diagonal has rank one and contains $(1,1)^{\mathsf T}$ in its image, so $\psi_1=\psi_2=\psi$. Every $\psi(u)$ for $u\ne0$ is a unit by the test on the line through $(u,0)$. The determinant on $(a,c),(d,b)$ is exactly the evaluation of $\Delta$. If it is nonzero under $\iota$, those two vectors form a basis of a rank-two subspace and the determinant must be a unit.

Conversely, every nonzero subspace has a column with a unit entry. For a rank-one subspace all pair determinants vanish. For a rank-two subspace some pair has a unit determinant. This verifies all ranks and gives inverse constructions functorially in $B$.
\end{proof}

\paragraph{Which quadrics are tested?}
Let $\mu_\iota:\Sym_F^2 W\to L$ send $[u][v]$ to $\iota(u)\iota(v)$. The degree-two part of $J$ is spanned by product differences in $\ker\mu_\iota$. The distinction between these and arbitrary elements of the kernel also arises for Sidon spaces~\cite[Proposition~20 of the preprint]{bsz}.

For instance take $R=F[X_1,\ldots,X_6]/(Q_0)$ with
\[
                 Q_0=X_1X_2+X_3X_4+X_5X_6.
\]
Its polar form has rank six in every characteristic. A product of linear forms has polar rank at most two. Hence $Q_0$ is irreducible and cannot be a difference of two products. Take $W$ with basis $e_1,\ldots,e_6$ and $\iota(e_i)=\bar X_i/\bar X_1$ in $\operatorname{Frac}(R)$, with $e=e_1$. Clearing the common denominator identifies the quadratic kernel with $F Q_0$, whereas $J=0$. This is why Section~\ref{sec:kernel} proves that the specific kernel there is spanned by actual determinant tests.

\subsection{A dense open without extra variables}
\begin{proof}[Proof of Theorem~\ref{thm:domain}]
Write $A=F[x_1,\ldots,x_k]/(f_1,\ldots,f_b)$. Compute the $f_j$ by a finite sequence of additions, scalar operations and multiplications, including every input $x_i$ even if unused. Let $W\subset A$ be the $F$-span of $1$ and the actual values of all gates in $A$. Take $e=1$ and $\iota$ the inclusion into $\operatorname{Frac}(A)$. Then $g=H_\iota|_{[u]=u}$ is nonzero in $A$.

In the ring on the right of~\eqref{eq:scalar}, send each $x_i$ to $[\bar x_i]$. By induction each gate with value $u$ evaluates to $[u]$. Linear steps are built into $W$, and a multiplication with $uv=w$ uses $[u][v]=[w][1]$. Thus the outputs $f_j$ vanish. This defines a map from $A$, and each $u\in W$ maps to $[u]$ by linearity. In particular $g$ maps to a unit. The resulting map from $A[1/g]$ is inverse to evaluation on the generators, hence on the localizations. Finally $\dim_F W\le L+1$.
\end{proof}

\begin{example}[The open can be proper]\label{ex:line}
For $W=\langle 1,t\rangle_F\subset F(t)$ with $e=1$ the scheme is
\[
        \Spec F[T,1/(T^{q^2}-T)].
\]
Indeed all tests are polynomials of degree at most two in $T=[t]$, and every monic quadratic $T^2+bT+c$ occurs as $T(T+b)-(-c)\cdot 1$. The deleted closed points have degrees one and two, and their geometric support is exactly $\F_{q^2}$. Over $\F_{q^j}$ the number left is $q^j-q^{\gcd(2,j)}$.
In contrast, taking $A=\F_{q^a}$ in Theorem~\ref{thm:domain} gives exactly $\Spec\F_{q^a}$, with $a$ points over $\F_{q^j}$ if $a\mid j$ and none otherwise.
\end{example}

\begin{proposition}[Rigidity over the ground field]\label{prop:rigid}
In every rank, if $\rQ(Q)(F)\ne\varnothing$, then $\rQ(Q)\simeq\Spec F$.
\end{proposition}
\begin{proof}
An $F$-realization has a kernel in $H$ of codimension $r_0$. This kernel has prescribed rank zero, so every realization over every test algebra vanishes on it. Its complement given by the chosen basis has fixed images. The resulting unique matrix over each algebra is the base change of the original one.
\end{proof}
In particular one cannot demand an exact realization of the whole affine line. This also explains why Theorem~\ref{thm:main} uses geometric lifts.

\section{Encoding the lines of a projective configuration}\label{sec:encoding}
Let $M$ be a simple rank-three ordinary matroid on $m$ labels with a chosen frame $1,2,3,4$, meaning that every three of these labels form a basis. Write $Y=Y_F(M)$ for the projective realization scheme in which this frame is
\[
       [e_1],\ [e_2],\ [e_3],\ [e_1+e_2+e_3]\quad\text{in }\PP^2_F.
\]
Here brackets on projective vectors denote directions. For each nonbasis triple the determinant is zero, and for each basis it is a unit in local representatives. Over a ring, a direction is a locally free rank-one direct summand of the free module of rank three. Throughout, \emph{distinct} means distinct in every geometric fiber. Equivalently, the two-row minors of the pair of local column lifts generate the unit ideal. Merely having unequal sections would not suffice. Each pair extends to a basis, so each pair spans a rank-two direct summand locally. In particular determinant zero means membership of the third vector in that span, also over nonreduced rings. Assume $Y$ nonempty.

Let $\LL$ be the set of rank-two flats $L$ of size $k_L\ge 3$, called long lines. Write
\[
 \ell=|\LL|,\qquad h=\sum_{L\in\LL}(k_L-1),\qquad
 a=\#\{i:i\text{ lies on no long line}\}.
\]
\begin{theorem}[Rank reduction]\label{thm:reduce}
There is a loopless rank-two $q$-matroid $Q$ on a space of dimension
\[
             n=12h+6a\le 4m(m-1)
\]
such that $\rQ(Q)$ is geometrically connected. It has an open subscheme isomorphic over $F$ to an open of $Y\times_F\A^d_F$ surjective over $Y$, where
\[
             d=7+\ell+h+a\le 7+\binom{m}{2}.
\]
\end{theorem}
Here $m$ measures the ordinary configuration. The bound on $n$ does not count the subspaces on which ranks are specified.

\paragraph{Proof strategy.}
We first build vectors encoding the lines of $M$ and arrange that their extra $F$-directions do not coincide. Section~\ref{sec:kernel} then determines the quadratic tests of $Q$ independently of the chosen configuration. In Section~\ref{sec:chart} we recover $Y$ on an open and use the complement to prove geometric connectedness.

\subsection{One auxiliary point on each long line}
For each $L$ fix an ordered pair $a_L,b_L$ of different labels on $L$ and add one new label $d_L$ on that line. Use the following collection $\GG$ of groups.
\begin{itemize}
\item for $i\in L\setminus\{a_L\}$ take the triple $g=(a_L,d_L,i)$,
\item for each label on no long line take a singleton group.
\end{itemize}
There are $G=h+a$ groups. Require all named points (original and auxiliary) to be distinct. In every triple choose nonzero representatives $w_{g,j}$ of its three points with
\begin{equation}\label{eq:sum}
                  w_{g,a_L}+w_{g,d_L}+w_{g,i}=0.
\end{equation}
There is one free common scale in this choice, since three distinct collinear points have a unique relation up to scale with every coefficient nonzero. A singleton has a free scale as well. Over rings the same assertion holds locally with unit coefficients by the pair conditions.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, font=\small]
\definecolor{acc}{RGB}{23,90,119}
\draw[very thick,acc] (0,1.2)--(5.4,1.2);
\foreach \x/\name in {.45/{a_L},1.7/{b_L},4.95/{c}}{
  \fill[acc] (\x,1.2) circle (2.5pt);
  \node[above=3pt] at (\x,1.2) {$\name$};}
\draw[thick,acc,fill=white] (3.25,1.2) circle (3.2pt);
\node[below=4pt] at (3.25,1.2) {$d_L$};
\node at (2.7,0.03) {one auxiliary point};
\draw[->,thick,acc] (5.75,1.2)--(6.73,1.2);
\foreach \y/\name/\third in {1.73/1/b_L,0.72/2/c}{
 \node at (7.55,\y) {$g_{\name}$};
 \foreach \x/\v in {8.7/a_L,10/d_L,11.3/\third}{
   \node[draw=acc,rounded corners=1.8pt,minimum width=.92cm,minimum height=.57cm,fill=acc!6] at (\x,\y) {$\v$};}
 \node at (9.35,\y) {$+$};\node at (10.65,\y) {$+$};
 \node[right] at (11.9,\y) {$=0$};}
\foreach \x in {8.7,10} {\draw[densely dashed,thick,acc] (\x,1.42)--(\x,1.03);}
\node at (10.2,0.03) {two independent choices of scale};
\end{tikzpicture}
\caption{A line with three original points. Each box stands for the vector representing that occurrence. A dashed link requires proportional vectors. Only the two shared labels impose such conditions between these groups.}\label{fig:line}
\end{figure}

Define $D_g=F^g/F(1,1,1)$ for a triple, with generators $u_{g,j}$ given by the three coordinate vectors. For a singleton put $D_g=F$ with generator $1$. Then the chosen vectors give maps $w_g:D_g\to K^3$ over a geometric point with field $K$. Each is injective after scalar extension to $K$. We shall use all $F$-directions of $D_g$. Those other than the named generators will be called \emph{private} to $g$.

\begin{lemma}[Separation]\label{lem:sep}
Over every geometric point of $Y$ the auxiliary points can be chosen so that two directions from different groups have equal projective images only if they bear the same name. This is an open condition. For such a choice and distinct groups $g,g'$ on the same line, put $w_{g',a_L}=r w_{g,a_L}$ and $w_{g',d_L}=s w_{g,d_L}$. Then $r/s\notin F^\times$.
\end{lemma}
\begin{proof}
Use a coordinate on the line with $a_L$ at infinity, $d_L$ at $u$, and the third point of the group at $z_i$. The projective image of $\PP(D_g)(F)$ consists of infinity and
\[
                     u+\lambda(z_i-u),\qquad\lambda\in F.
\]
Indeed the images of the three named directions determine a projectivity from the standard $F$-subline. For $\lambda\ne0,1$ this expression varies with $u$. Two such expressions from different groups on the line cannot coincide identically, by comparison of slopes and then of the $z_i$. None is identically $u$ or a fixed point. Auxiliary coordinates on different lines are independent. Avoiding the finitely many unwanted coincidences leaves a nonempty open over the infinite field $K$, also for $q=2$ when no private directions occur.

If $r/s\in F^\times$, the two projective $F$-sublines would be identical in the common basis provided by $a_L,d_L$. They have $q+1\ge3$ points but only two shared names. This contradicts separation.
\end{proof}

\subsection{The ground space}
Index the three coordinate positions by the standard basis $f_1,f_2,f_3$ of $F^3$. Take
\[
 W=\bigoplus_{g\in\GG} W_g,\qquad W_g=D_g\otimes_F F^3,\qquad
 H=W\oplus W.
\]
Choose a reference occurrence $g(i)$ for each named label $i$. The normalizing vector is $e=u_{g(1),1}\otimes f_1$. In $S_W$ form a matrix $X_i$ with a row for each occurrence of $i$,
\begin{equation}\label{eq:matrix}
 (X_i)_{g,j}=[u_{g,i}\otimes f_j]\qquad (g\ni i,\ 1\le j\le3).
\end{equation}
The triple sums are built into $W$. Let $I$ be the ideal of all two-row, two-column minors of the $X_i$. The next step shows why these few equations suffice for an entire rank function.

\section{All quadratic identities of the encoding}\label{sec:kernel}
Fix any separated lift over an algebraically closed field $K$ as in Lemma~\ref{lem:sep}. Introduce independent indeterminates $t_g$ and the nine entries of a $3\times3$ matrix $C$ over $K$. Define $P:W\to K[t_g,C]$ by linear extension of
\begin{equation}\label{eq:tag}
                P(u\otimes f_j)=t_g(Cw_g(u))_j\qquad(u\in D_g).
\end{equation}
It is injective, since the variables $t_g$ distinguish the groups and the entries of $C$ distinguish coordinates within a group.

\begin{theorem}[Quadratic kernel]\label{thm:kernel}
The $F$-linear map
\[
 \Sym_F^2(W)\longrightarrow K[t_g,C],\qquad [u][v]\longmapsto P(u)P(v),
\]
has a basis of its kernel given by the minors in~\eqref{eq:matrix} defining $I$, with each unordered pair of rows and columns taken once. Its nullity is
\[
                          3\sum_i\binom{\nu_i}{2},
\]
where $\nu_i$ counts the occurrences of $i$ among the groups, including auxiliary labels in the sum.
\end{theorem}
\begin{proof}
All the indicated minors vanish since representatives of the same point are proportional. For the converse, compare the coefficients of $t_g^2$ and $t_g t_{g'}$. For one group the linear forms in the entries of $C$ obtained from an $F$-basis of $W_g$ after dropping $t_g$ are independent over $K$. The map on its symmetric square is injective in every characteristic.

For a mixed term fix distinct groups $g,g'$. Let $V_g$ be the $K$-span of the image of $w_g$. With the coordinates of $C$ ordered by input and then output, the map sending a slot to its coefficient vector is
\[
       A_g=(w_g)_K\otimes 1_{K^3},\qquad \im A_g=V_g\otimes_K K^3.
\]
Write the mixed coefficient tensor as a matrix $B$ over $F$, with bases in $W_g,W_{g'}$ indexing rows and columns. The mixed quadratic vanishes exactly when
\begin{equation}\label{eq:alt}
                   T=A_g B A_{g'}^{\mathsf T}
                   \quad\text{is alternating}.
\end{equation}
Indeed, with $z$ the column of the nine entries of $C$ in that order, the coefficient of $t_g t_{g'}$ is $z^{\mathsf T}Tz$. It is zero exactly when the diagonal vanishes and $T+T^{\mathsf T}=0$. We use both conditions in characteristic two.

\smallskip\noindent\emph{Intersection of dimension at most one.}
The column spaces of $T$ and $T^{\mathsf T}$ coincide. By injectivity of the $A$'s, these spaces are the column spaces of $A_gB$ and $A_{g'}B^{\mathsf T}$, respectively. They lie in
\[
                       (V_g\cap V_{g'})\otimes_K K^3 .
\]
If $B\ne0$, the intersection must be a line. A nonzero column of $B$, resolved along $f_1,f_2,f_3$, then has a nonzero component in $D_g$ mapping to that line. A nonzero row gives an $F$-direction of $D_{g'}$ mapping to it as well. By separation these are occurrences of the same name $i$. Choose bases starting with these generators. The inverse image of the common line in $D_g\otimes_F K$ is $K u_{g,i}$, whose intersection with $D_g$ is $F u_{g,i}$. The corresponding statement holds for $g'$. Thus every component of every column and row is supported in the prescribed direction. This forces $B$ to be supported on the single $3\times3$ block for $(i,i)$. The two generators map to proportional vectors, so~\eqref{eq:alt} says that this block is alternating. Its three elementary alternating matrices give exactly the three minors between these two rows of $X_i$.

\smallskip\noindent\emph{Intersection of dimension two.}
Both groups are triples on the same long line. Indeed different long lines have different spans because two points on one and a point off it form a basis of $M$. Use the shared names $a_L,d_L$ as ordered bases on the two sides. In coordinates of their common plane the two maps are the identity and $\operatorname{diag}(r,s)$ as in Lemma~\ref{lem:sep}. Alternation is preserved and reflected by embedding a matrix as $D T D^{\mathsf T}$ for a full-column-rank $D$, using a left inverse. Thus the condition is that
\[
           \begin{pmatrix}
             rB_{11}&sB_{12}\\ rB_{21}&sB_{22}
           \end{pmatrix}
           \quad\text{be alternating}.
\]
The off-diagonal equation is $sB_{12}=-rB_{21}^{\mathsf T}$. Since $B$ has entries in $F$ and $r/s\notin F$, both blocks vanish. Each diagonal block is alternating, giving the three minors for each of the two shared labels.

In each mixed summand the displayed generators are independent, as seen in these bases. Different unordered group pairs occupy different summands. Counting the three generators per pair of occurrences proves the formula.
\end{proof}

The field of coefficients is essential. Allowing arbitrary $K$-linear relations in the mixed block would invalidate the argument using $r/s$. The rank tests require only coefficients in $F$.

\begin{corollary}[The full realization scheme]\label{cor:full}
Set $\iota(u)=P(u)/P(e)$ in the rational function field $K(t_g,C)$ and take $Q=Q(\iota)$. The rank function is independent of the separated lift. With $H_\iota$ as in Section~\ref{sec:model},
\begin{equation}\label{eq:full}
            \rQ(Q)=\Spec\big((S_W/(I,[e]-1))[1/H_\iota]\big).
\end{equation}
\end{corollary}
\begin{proof}
The denominator does not change homogeneous tests. By Theorem~\ref{thm:kernel}, every vanishing $\Delta$ belongs to the $F$-span of the listed minors. Each minor itself is a $\Delta$ vanishing under $\iota$. Thus $J=I$ as ideals. These tests and the injectivity of $\iota$ determine all ranks by Lemma~\ref{lem:copies}. Both are independent of the lift.
\end{proof}
The description also determines $Q$ directly from the groups, once $Y$ is known to be nonempty. For each pair, test membership of its $\Delta$ in the $F$-span of the minors by linear elimination. A nonzero subspace has rank two exactly when some pair in a basis fails this membership test. Thus no choice of a common generic point of all components of $Y$ is needed.

In particular the argument identifies equations before taking radicals. All the nonzero tests remain to be inverted. We now check that they leave points over every configuration.

\section{The open chart and the rest of the realization scheme}\label{sec:chart}
\subsection{Recovering the framed configuration}
For a point of~\eqref{eq:full} over an $F$-algebra $B$, denote the transpose of row $g$ of $X_i$ by $v_{g,i}$, and the reference vector $v_{g(i),i}$ by $v_i$. Each coordinate is a unit, since it evaluates a nonzero element of $W$. The minors in $I$ therefore give $v_{g,i}=c_{g,i}v_i$ for a unique unit $c_{g,i}$. More generally each direction of $D_g$ gives a vector by the same linear rule. Choose one nonzero $F$-representative of each such direction. For any two directions distinct after identifying occurrences of the same name, the determinant of the first two coordinates is a unit. In fact it is a $\Delta$ whose polynomial under~\eqref{eq:tag} is nonzero, since two independent vectors can be sent to independent first two coordinates by a suitable $C$.

Let $U_M$ be the open in~\eqref{eq:full} defined by the additional tests
\begin{equation}\label{eq:bases}
                \det(v_i,v_j,v_k)\in B^\times
                \qquad\text{for each basis }\{i,j,k\}\text{ of }M.
\end{equation}
Every nonbasis triple belongs to a long line. By~\eqref{eq:sum} its representatives lie in the span of $v_{a_L},v_{d_L}$, so its determinant vanishes over $B$. We can thus normalize the frame to obtain a morphism $U_M\to Y$.

\begin{proposition}[Product chart]\label{prop:chart}
Over $Y$, the scheme $U_M$ is isomorphic to an open of $Y\times_F\A^{8+\ell+G-1}_F$. The projection $U_M\to Y$ is smooth and surjective with geometrically irreducible fibers.
\end{proposition}
\begin{proof}
We describe the coordinates and their inverses over arbitrary test algebras.

\smallskip\noindent\emph{Projective representatives.}
On $Y$ use the displayed standard lifts $p_1,\ldots,p_4$ of the frame. For any other original label $i$, fix two of the first three labels that form a basis with $i$. Such a pair exists because the first three span. The remaining coordinate of the direction of $i$ is invertible in local lifts, so setting it to one gives a global vector $p_i$. For each auxiliary label take
\[
                     p_{d_L}=p_{a_L}+\rho_L p_{b_L},
                     \qquad \rho_L\in B^\times.
\]
Indeed the group $(a_L,d_L,b_L)$ places the auxiliary vector in the span of the chosen pair. After undoing the matrix $A$ below, write
\[
 A^{-1}v_{d_L}=\lambda p_{a_L}+\mu p_{b_L}.
\]
The two coefficients are uniquely determined since the pair extends to a basis. Both are units by fiberwise distinctness, so $\rho_L=\mu/\lambda$. Keep the open where all named directions are distinct.

\smallskip\noindent\emph{A change of coordinates.}
Apply a matrix $A\in\GL_3$ with $A_{11}=1$ to these vectors. This accounts for eight parameters in an open of affine space. To recover it from a realization set
\[
       D=(v_1\ v_2\ v_3),\qquad b=D^{-1}v_4,\qquad
       A=b_1^{-1}D\,\operatorname{diag}(b_1,b_2,b_3).
\]
Each $b_i$ is a unit by the frame conditions. The first entry of $v_1$ is $1$ by the choice of $e$, so the formula gives the unique such matrix carrying the standard frame to these directions. Applying $A^{-1}$ followed by the chosen coordinate normalizations recovers the points of $Y$ and the $\rho_L$.

\smallskip\noindent\emph{Representatives in each group.}
For a triple, take the relation among the three $A p_i$ with coefficient $1$ at $d_L$, and multiply each vector by its coefficient. The other coefficients exist uniquely and are units, since the two remaining vectors form a basis of the line locally and the new direction avoids both. Uniqueness glues the local formulas. Multiply all three resulting vectors by one free unit for the group. For a singleton just multiply its vector by a unit. Let $\gamma$ be the coefficient of $A p_1$ in the chosen relation for $g(1)$, or $1$ for a singleton. Since $A p_1$ has first coordinate one, $[e]=1$ fixes that group's scale to $\gamma^{-1}$. Thus $G-1$ scales remain.

The sum relations make these assignments well defined on $W$. Proportionality gives all equations of $I$. Restrict to the open where $H_\iota$ is invertible. The recovery formulas are inverse to this construction, including the scales, which are obtained as ratios of representatives of the same direction. This proves the claimed isomorphism over $Y$.

Finally, fix any geometric point of $Y$. Take a separated lift and regard $t_g,C$ in~\eqref{eq:tag} as variables. For this very lift each factor of $H_\iota$ is a nonzero polynomial before normalization, by Theorem~\ref{thm:kernel} and injectivity. Over the infinite geometric field one may simultaneously avoid their zero sets and choose $C$ invertible and all $t_g$ nonzero. Divide every slot by the value of $P(e)$. This gives a point of $U_M$ over the prescribed configuration. The fibers are consequently nonempty opens of affine space over geometric points, and the projection is smooth.
\end{proof}

\subsection{A common locus of collinear configurations}
To specify $U_M$ we inverted cubic determinants in addition to the linear and quadratic tests in~\eqref{eq:full}. Dropping the cubic conditions lets all named points become collinear. The key is to achieve this specialization without losing even one of the required units.

\begin{proposition}\label{prop:connected}
The scheme in~\eqref{eq:full} is geometrically connected.
\end{proposition}
\begin{proof}
Work over an algebraically closed extension $K$ of $F$. Let $Z$ be the closed subscheme on which every determinant of three named vectors vanishes, including those in~\eqref{eq:bases}.

First fix any $K$-point of the full scheme. Apply the same variable $3\times3$ matrix $C$ to all its occurrence vectors. This preserves the sum relations and the proportionality equations. Each factor of $H_\iota$ before renormalization is a polynomial in $C$ of degree at most two, nonzero at the identity. This includes the first coordinate used to renormalize. On the open where all factors survive, divide by that coordinate. We obtain a morphism from an irreducible open of $\A^9_K$ into the full scheme passing through the original point.

This open meets the rank-two matrices. Indeed a nonzero polynomial of degree at most two has some monomial using at most two columns. Setting a remaining column to zero leaves a nonzero polynomial. Hence the polynomial stays nonzero after substitution $C=DE$ with $D$ of size $3\times2$ and $E$ of size $2\times3$, since every matrix of rank at most two factors this way. Here the discarded column can depend on the individual test. After substitution, we work in a single polynomial ring in the entries of $D,E$, so the product of these finitely many nonzero polynomials is nonzero. Its nonvanishing open meets the open where both factors have rank two. The corresponding image belongs to $Z$. Thus every closed point is in an irreducible subset meeting $Z$. In particular, starting with a point provided by Proposition~\ref{prop:chart} shows $Z\ne\varnothing$. This argument uses the fixed ideal $I$. It does not apply Theorem~\ref{thm:kernel} anew to a collinear configuration.

To see that $Z$ is irreducible, divide each named vector by its first coordinate, writing its direction as $(1,x_i,z_i)^{\mathsf T}$. The differences $x_i-x_j$ are units for distinct labels. The determinants with any fixed pair force
\[
                        z_i=\alpha+\beta x_i
                        \qquad\text{for every }i
\]
for unique $\alpha,\beta$. In a group $(a_L,d_L,i)$ the three coefficients giving sum zero are a common unit times
\[
               (x_{d_L}-x_i,\ x_i-x_{a_L},\ x_{a_L}-x_{d_L}).
\]
Singleton scales remain free, and the normalization fixes one group scale. These formulas and their inverses identify $Z$ with a nonempty open of $\A_K^{m+\ell+2}\times(\mathbb G_m)^{G-1}$, using the $x_i,\alpha,\beta$ and the remaining scales. The open conditions are the unit differences and the factors of $H_\iota$.

As the scheme is of finite type over $K$, any nonempty open and closed subset disjoint from $Z$ would contain a closed $K$-point. Its connected subset constructed above could not meet $Z$, a contradiction. As $Z$ is connected, this proves the claim.
\end{proof}

\Needspace{9\baselineskip}
\begin{proof}[Proof of Theorem~\ref{thm:reduce}]
Combine Propositions~\ref{prop:chart} and~\ref{prop:connected}. Each triple contributes six dimensions to $W$, each singleton three. Distinct long lines share no pair, so
\[
 h\le \tfrac23\sum_L\binom{k_L}{2}\le \tfrac23\binom{m-a}{2},
 \qquad \ell+h=\sum_L k_L\le\binom{m-a}{2}.
\]
Therefore $n\le 8\binom{m-a}{2}+6a$ and $d\le7+\binom{m-a}{2}+a$. Each right side is convex in $a$ and takes its maximum on $[0,m]$ at $0$ for $m\ge4$.
\end{proof}

\Needspace{11\baselineskip}
\begin{example}[One collinearity]\label{ex:five}
Take a frame and a fifth point, requiring $\{1,2,5\}$ to be the only nonbasis triple. Then $p_5=(1,\lambda,0)^{\mathsf T}$ with $\lambda$ and $\lambda-1$ invertible. The latter test comes from $\{3,4,5\}$. Here $Y=\A^1_F\setminus\{0,1\}$. Take $1$ as pivot and $d_L$ as the new label. The groups are
\[
           (1,d_L,2),\quad(1,d_L,5),\quad(3),\quad(4).
\]
There are two repeated labels and six independent quadratic identities over $F$. The ground dimension is $36$, and the open chart is a nonempty open in $Y\times\A^{12}_F$. The collinear locus in the full scheme has dimension $6+2+3=11$. It lies outside $U_M$ because all nine basis determinants vanish there. Section~\ref{sec:finite} checks the specialization of Proposition~\ref{prop:connected} in this example.
\end{example}

\section{From rank reduction to all singularities}\label{sec:target}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{The ordinary input.}
Let $X=\Spec R$. Regard $R$ as a finite-type $\mathbb Z$-algebra via the prime field $F_0=\F_p$. Cartwright's theorem~\cite[Theorem~5.3]{cartwright17} gives a simple rank-three matroid $M$ whose projective realization scheme is an open of $\Spec R\times_{\mathbb Z}\A^N_{\mathbb Z}$ projecting surjectively onto $\Spec R$. We use only this qualitative statement. The realization scheme in that theorem is the quotient by projective transformations of the scheme-theoretic incidence locus with basis triples required to be independent. The action is free.

\smallskip\noindent\emph{Why a frame is available.}
At one geometric realization choose a basis $A,B,C$. A label off all three sides gives a frame with $A,B,C$. If there are nonvertex labels $P$ on $AB$ and $Q$ on $AC$, then $B,C,P,Q$ form a frame. This covers any two distinct sides after relabelling. If neither case occurs, all labels except one lie on a single line. A projective transformation scaling the complementary coordinate then fixes every label, contrary to freeness. The frame obtained this way is a property of the bases of $M$ and hence works on the entire scheme.

Normalizing the ordered frame identifies this quotient with the framed realization scheme. For any local lifts of the four directions, the matrix $D\operatorname{diag}(D^{-1}v_4)$, with $D=(v_1\ v_2\ v_3)$, carries the standard frame to them. Rescaling the lifts changes this matrix only by a common unit. Its projective class therefore glues, and its inverse gives the normalization over arbitrary test rings. This description commutes with base change.

\smallskip\noindent\emph{Returning to the prescribed field.}
After base change to $F$ the target is
\[
       \Spec(R\otimes_{F_0} F)
       \simeq\coprod_{\sigma\in\operatorname{Gal}(F/F_0)}
             \Spec(R\otimes_{F,\sigma} F),
\]
using $F\otimes_{F_0}F\simeq\prod_\sigma F$. The identity summand is $X$. Restricting to its open and closed preimage gives an open $Y_0$ in $Y_F(M)$ isomorphic to an open of $X\times_F\A^N_F$ surjective over $X$.

Apply Theorem~\ref{thm:reduce} to $Y_F(M)$, and restrict the chart to $Y_0$. The resulting $U$ is an open in $X\times_F\A^{N+d}_F$ surjective over $X$ under the identification. The entire realization scheme stays geometrically connected. Any closed point of the nonempty finite-type open $U$ has finite residue field over $F$, giving the asserted representation.

Over $K$ each fiber is a nonempty open in affine space, so each $x$ has a $K$-point above it. Translating the affine coordinates by their values there and completing gives~\eqref{eq:completion} with $s=N+d$. An affine neighborhood suffices for any local question on a finite-type $F$-scheme.

\smallskip\noindent\emph{Minimality.} In rank zero the only map is the zero map. In rank one the sum of the rank-zero subspaces has rank zero by submodularity. The matrix must vanish on this sum. On the quotient a single normalized linear functional remains, taking unit values on every nonzero $F$-vector over each test algebra. This gives an open of affine space, hence a smooth scheme. Neither lower rank can yield the local ring of a double point even after adding formal variables.
\end{proof}

\begin{example}[Two different singularities]
For the origin of $\Spec F[u,v]/(uv)$ the completed ring is
$K[[u,v,z_1,\ldots,z_s]]/(uv)$, with two branches. For $\Spec F[u,v]/(u,v)^2$ it is $K[[u,v,z_1,\ldots,z_s]]/(u,v)^2$, with two independent square-zero directions whose product also vanishes. A comparison of reduced schemes alone would lose both directions in the second example.
\end{example}

\section{An exact nonreduced realization}\label{sec:double}
Nonreduced schemes also occur for ordinary rank-three matroids, for example the Perles matroid in characteristic five~\cite[Remark~1.8]{kl}. Here we determine the entire coordinate ring of a rank-two $q$-matroid in characteristic two, directly from its subspace tests.

\begin{proposition}\label{prop:double}
There is a loopless rank-two $q$-matroid with $q=2$ on $\F_2^{22}$ whose entire normalized realization scheme is
\[
                   \Spec E[\varepsilon]/(\varepsilon^2),
                   \qquad E=\F_{2^{162}},
\]
viewed over $\F_2$.
\end{proposition}
\begin{proof}
Let $f(T)=T^{162}+T^{81}+1$, the cyclotomic polynomial for order $243$ reduced modulo two. Its roots have order $243$ since $3$ is the only prime dividing $243$ and the roots of $T^{81}-1$ have been excluded. The order of $2$ modulo $243$ is $162$. Indeed $2^{81}\equiv-1$ and $2^{54}\not\equiv1$ modulo $243$, excluding the two maximal proper divisors of $162$. The Frobenius orbit of a root therefore has size $162$, proving irreducibility. Put $E=\F_2[t]=\F_2[T]/(f)$ and $x=t^{122}$, so $x^2=t$.

Use the inclusion of the following space in $E$ in Lemma~\ref{lem:copies}, with $e=1$.
\[
     I_0=\{0,1,2,3,6,9,18,27,54,81\},\qquad
     W=\langle t^i:i\in I_0\rangle_{\F_2}+\F_2 x .
\]
All eleven exponents are distinct below $162$. Write $T=[t]$ and $Z=[x]$ in the coordinate ring. The steps $1+1=2$, $2+1=3$, then $k+k=2k$ and $2k+k=3k$ for $k=3,9,27$ produce all the positive exponents in $I_0$. The product tests force $[t^i]=T^i$ along this chain. Since $t^{81}t^{81}=1+t^{81}$ and $x^2=t$, there is a map into the coordinate ring from
\[
      D=\F_2[T,Z]/(f(T),Z^2-T)
        \simeq E[\varepsilon]/(\varepsilon^2),\quad
        T\mapsto t,\quad Z\mapsto x+\varepsilon .
\]

For the inverse send $t^i$ to $t^i$ and $x$ to $x+\varepsilon$ in $D$. We must check every vanishing product difference. The decomposition
\[
                 E=\bigoplus_{j=0}^{80}
                  t^j\langle 1,t^{81}\rangle_{\F_2}
\]
places a monomial in the summand indexed by its exponent modulo $81$. This follows from the equation for $t^{81}$. Products of two ordinary powers and $x^2=t$ use indices in $I_0+I_0$ modulo $81$. Products $xt^i$ use indices in
\[
              41+I_0=\{14,41,42,43,44,47,50,59,68\}
                       \pmod {81}.
\]
Direct addition shows that these sets are disjoint. In any linear relation among products, the mixed contribution $x\sum_i b_i t^i$ must therefore vanish separately. Its correction $\varepsilon\sum_i b_i t^i$ vanishes too, and $x^2$ is unchanged in characteristic two. Hence all product identities lift. The required nonzero tests reduce to nonzero elements of $E$ and are units in $D$. This gives the reverse homomorphism from the localized coordinate ring to $D$. The two compositions fix $T,Z$ and all $[u]$, respectively. Since the images of the inverted elements determine their inverses, the maps are mutually inverse.
\end{proof}

Over an algebraic closure the example consists of $162$ double points. The nilpotent survives every rank test. At the point defined by $T=t$, $Z=x$, the tangent space relative to $\F_2$ is one-dimensional over $E$. Indeed $f'(t)=t^{80}\ne0$ forces $T=t$ in every lift reducing to $t$ over $E[u]/(u^3)$. The first-order choices $Z=x+c u\bmod u^2$ are unrestricted. A lift $Z=x+c u+b u^2$ modulo $u^3$ would require $c^2=0$, so no nonzero tangent extends. Section~\ref{sec:finite} checks this obstruction directly from the original product equations.

\section{Finite checks and a failure of separation}\label{sec:finite}
These checks use only the Python standard library. To reproduce them, extract the lines beginning with \texttt{\%Q06\ } from the source, remove this five-character prefix and run the result under Python 3.9 or later with assertions enabled.

For triples sharing two labels take the vectors $(r_g,0)$, $(0,1)$ and $(-r_g,-1)$ in a fixed plane, with three coordinate slots for each of the first two. The script expands products in the independent variables of~\eqref{eq:tag}, resolves extension coefficients over $F$, and performs elimination over $F$. In the table $\omega^2=-1$ in $\F_9$, and $\theta^3=\theta+1$ in $\F_8$.
\begin{center}
\small
\begin{tabular}{@{}lccrrr@{}}
\toprule
$F$ & $(r_g)_g$ & Separated & $\dim\Sym^2 W$ & Nullity & Minor span\\
\midrule
$\F_2$ & $(1,\theta,\theta^2)$ & yes & 171 & 18 & 18\\
$\F_3$ & $(1,\omega)$ & yes & 78 & 6 & 6\\
$\F_3$ & $(1,\omega,1+\omega)$ & yes & 171 & 18 & 18\\
$\F_3$ & $(1,2)$ & no & 78 & 15 & 6\\
\bottomrule
\end{tabular}
\end{center}
In the last row the named points are distinct, but a private direction of each group equals the third point of the other. For the first coordinate slots $a_g,d_g$ of the shared labels, $2a_1d_2-d_1a_2$ vanishes under~\eqref{eq:tag}. This mixed-label equation lies outside the minor span. Distinctness of the named points alone would therefore be insufficient.

\paragraph{Complete rank tests.}
For Example~\ref{ex:line} with $q=2$, testing all $67$ subspaces of $\F_2^4$ on the $8^4$ normalized matrices over $\F_8$ yields exactly six realizations.

For the five labels of Example~\ref{ex:five}, the script constructs a configuration over $\F_{2^{193}}$ and specializes the common matrix from rank three to rank two. At both ends the $18$ scalar slots are independent over $\F_2$, and the $171$ unordered products have binary rank $165$. The same six independent minors vanish at both ends. They therefore span both kernels, which certifies equality of \emph{every} product test without enumerating pairs of ground vectors. The ordinary configuration loses all nine bases under specialization, while the $q$-matroid is unchanged. The script also varies $\lambda$ by a square-zero parameter and checks that the lifted product table has the same kernel.

\paragraph{The double point.}
In Proposition~\ref{prop:double}, the $66$ unordered basis products have binary rank $52$ both before and after lifting. The script exhibits $14$ independent determinant tests, spanning the kernel, then linearizes these equations with $[1]=1$. Over $E$ the Jacobian has rank nine in ten variables. The quadratic term of the nonzero tangent lies outside its image, so the second-order correction equation has no solution. These finite checks illustrate the arguments above and are not needed as hypotheses.

\Needspace{15\baselineskip}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\begingroup
\small
\begin{thebibliography}{99}
\bibitem{bsz} C. Bachoc, O. Serra and G. Z\'emor, An analogue of Vosper's theorem for extension fields, \emph{Math. Proc. Cambridge Philos. Soc.} 163 (2017), 423--452, \href{https://doi.org/10.1017/S0305004117000044}{doi:10.1017/S0305004117000044}. See Proposition~20 in \href{https://arxiv.org/abs/1501.00602}{arXiv:1501.00602}.
\bibitem{cartwright17} D. Cartwright, Lifting matroid divisors on tropical curves, \emph{Res. Math. Sci.} 2 (2015), article 23, \href{https://doi.org/10.1186/s40687-015-0041-x}{doi:10.1186/s40687-015-0041-x}. See Theorem~5.3 in \href{https://arxiv.org/abs/1502.03759}{arXiv:1502.03759}.
\bibitem{degen} S. Degen and L. K\"uhne, Most $q$-matroids are not representable, \emph{Combinatorial Theory} 6(2) (2026), \#11, \href{https://doi.org/10.5070/C6.68695}{doi:10.5070/C6.68695}.
\bibitem{jp} R. Jurrius and R. Pellikaan, Defining the $q$-analogue of a matroid, \emph{Electron. J. Combin.} 25(3) (2018), \#P3.2, \href{https://doi.org/10.37236/6569}{doi:10.37236/6569}.
\bibitem{kl} L. K\"uhne and M. Larson, Absolute incidence theorems and tilings, preprint, \href{https://arxiv.org/abs/2512.14316v2}{arXiv:2512.14316v2} (2026).
\bibitem{laff} L. Lafforgue, \emph{Chirurgie des grassmanniennes}, CRM Monograph Series 19, American Mathematical Society, 2003. \href{https://laurentlafforgue.org/math/M02-31.pdf}{Author's text}, Proposition~I.13 and Theorem~I.14.
\bibitem{leevakil20} S. H. Lee and R. Vakil, Mn\"ev--Sturmfels universality for schemes, in \emph{A Celebration of Algebraic Geometry}, Clay Math. Proc. 18, Amer. Math. Soc., 2013, 457--468. \href{https://www.claymath.org/library/proceedings/cmip018c.pdf\#page=469}{Theorem~1.2} is numbered 1.3 in \href{https://arxiv.org/abs/1202.3934}{arXiv:1202.3934}.
\bibitem{qiu} Y. Qiu, V. Smaldore, Z. Wang, C. Zanella and F. Zullo, Construction of Regular Fat Linear Sets and Non-Representable $q$-Matroids, preprint (12 October 2026), \href{https://arxiv.org/abs/2610.17055}{arXiv:2610.17055}.
\bibitem{roy} B. Roy, Sparse point-line incidence systems: realizability, universality, and nilpotence, preprint (2026), \href{https://arxiv.org/abs/2612.08355}{arXiv:2612.08355}.
\end{thebibliography}
\endgroup
\end{document}